\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=*,itemsep=4pt,topsep=5pt}
\usepackage[margin=1.1in,headheight=15pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{182C3E}
\definecolor{sea}{HTML}{006267}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\EE}{\mathbb E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\heading}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\running}{Multiple topological recurrence}
\newcommand{\cP}{\mathcal P}

\newcommand{\Om}{\Omega}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dist}[1]{\|#1\|_{\T}}
\newcommand{\base}{\mathcal O}
\newcommand{\fib}{\Z/2\Z}
\newcommand{\rnd}[1]{\left\langle #1\right\rangle}

\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}

\newcommand{\cL}{\mathcal L}

\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\lab}{\operatorname{lab}}

\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\hypersetup{pdftitle={Multiple topological recurrence along generalized polynomials without measurable recurrence},
 pdfauthor={Sohail Farhangi (submitting contributor)},
 pdfsubject={100\% AI generated},
 pdfkeywords={admissible generalized polynomials, chromatic recurrence, mild mixing, distal systems, rigidity}}
\title{\bfseries\color{ink}Multiple topological recurrence\\[2pt]
along generalized polynomials\\[2pt]
without measurable recurrence}
\author{\normalsize Sohail Farhangi \textit{(submitting contributor)}\\[2pt]
  \small\color{ink}100\% AI generated}
\date{\normalsize 23 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We answer a question of Griesmer about the distinction between
topological and measurable recurrence in distal systems. Given
$\eta>0$ and an infinite odometer, we construct a set $S$ of
positive integers giving simultaneous open-set returns along
every finite family of admissible generalized polynomials in
every minimal system. In each of four systems there is nevertheless a set of
measure greater than $1/2-\eta$ disjoint from every one of its
translates by times in $S$. The systems are an ergodic two-point extension of the given odometer, a strictly
ergodic real-analytic skew rotation of the two-torus, a weakly
mixing rigid system and a mildly mixing system. The first three
are rigid along $2S$. In the fourth, the powers along $S$ have
an invertible weak operator limit on the whole Koopman space,
giving spectral disjointness from every strongly mixing system.
\end{abstract}

\section[The separation]{Which systems can witness nonrecurrence?}
\label{sec:open}

In a rotation of a compact abelian group, a set of positive Haar
measure overlaps its translates by every sufficiently small group
element. Indeed, translation is continuous in $L^1$. Thus times
which give open-set returns in every minimal rotation give
measurable returns in those rotations as well. Does the implication
survive a compact extension?

In B\k{e}dlewo in 2023, John T. Griesmer asked whether every set
of topological recurrence gives measurable recurrence in distal
systems \cite[slide~10]{GriTalk}. On the same slide he suggested
that a failure of measurable recurrence might be witnessed by
a weakly mixing system. We answer the question negatively
and confirm the suggestion, with the \emph{same set of times}.
For the distal witness, one compact extension by a group of
order two suffices. For the weakly mixing witness, we can
either retain rigidity or exclude it on every nontrivial factor.

The positive assertion is about multiple returns. For example,
fix any real $\alpha$. In every finite coloring of $\Z$ there are
arbitrarily large $n\in S$ for which some translate of
$\{0,n,n^2,n\lfloor\alpha n\rfloor\}$ is monochromatic.
Yet in each of four different systems (2 distal and 2 weakly mixing) a single event of nearly half
the measure has no return at any $n\in S$.

\newpage
\subsection{The result}

Write $\N=\{1,2,\ldots\}$, $\T=\R/\Z$ and $m$ for Haar probability
on $\T$. A topological system is a homeomorphism of a nonempty
compact metric space. It is \emph{minimal} if every orbit is
dense, \emph{strictly ergodic} if minimal with a unique invariant
probability, and \emph{distal} if every two distinct points stay
a positive distance apart under all common iterates. A measure
system is an invertible probability-preserving transformation.
A set $S\subseteq\N$ gives \emph{measurable recurrence} for such
a system if for every $A$ of positive measure there is an $n\in S$
with $\mu(A\cap T^{-n}A)>0$.

Write $U_T f=f\circ T$ on complex $L^2$. A system is \emph{rigid}
if $U_T^{m_i}\to I$ strongly for some $m_i\to\infty$,
\emph{weakly mixing} if it has no nonconstant eigenfunctions, and
\emph{mildly mixing} if $U_T^{m_i}f\to f$ in norm for some such
sequence implies that $f$ is constant. The Kronecker factor is
generated by the eigenfunctions. An odometer is addition by one
on an inverse limit of finite cyclic groups with their natural
reduction maps and Haar probability. We use the admissible class
$\cA$ of Bergelson, H{\aa}land Knutson and McCutcheon
\cite{BHKM}, defined in Section~\ref{sec:expr}. It contains, for
example, $n^2$ and $n\lfloor\alpha n\rfloor$ for every real
$\alpha$.

\begin{mainthm}\label{th:main}
Fix $0<\eta<1/2$ and any infinite odometer $(\base,\lambda,R_0)$.
There is one infinite set $S\subset\N$ with the following properties.
\begin{enumerate}
\item \textbf{Multiple admissible generalized polynomial topological
recurrence.} For any minimal $(Y,R)$, nonempty open $W\subset Y$,
and $q_1,\ldots,q_k\in\cA$, there are arbitrarily large $n\in S$ with
\begin{equation}\label{eq:open}
 W\cap R^{-q_1(n)}W\cap\cdots\cap R^{-q_k(n)}W\ne\varnothing .
\end{equation}
For every finite coloring of $\Z$ and arbitrarily large $n\in S$,
there is an $a\in\Z$ for which
\begin{equation}\label{eq:color}
                  a,\ a+q_1(n),\ldots,a+q_k(n)
\end{equation}
all have the same color.
\item \textbf{Four failures of single measurable recurrence.}
In each of the following four classes there is a system $(X,\mu,T)$
with an event $A$ satisfying
\begin{equation}\label{eq:zero}
 \mu(A)>\tfrac12-\eta,\qquad A\cap T^{-n}A=\varnothing
 \quad\text{for every } n\in S.
\end{equation}
 \begin{enumerate}
 \item An ergodic rigid two-point extension
 $(x,e)\mapsto(R_0x,e+\chi(x))$ of the prescribed odometer,
 with product measure and the given base as its Kronecker factor.
 \item A strictly ergodic, real-analytic distal diffeomorphism
 $T(x,y)=(x+\alpha,y+\beta+\varphi(x))$ of $\T^2$, with Haar
 measure, for which $A$ is compact. Its Kronecker factor is
 measurably the rotation by $(\alpha,2\beta)$ on $\T^2$.
 \item A weakly mixing rigid system.
 \item A mildly mixing system whose Koopman representation is
 $p$-generated as a Hilbert space for every free ultrafilter $p$
 on $\Z$ with $S\in p$. Its reduced maximal spectral type is
 singular to that of every strongly mixing system.
 \end{enumerate}
\end{enumerate}
Both distal systems have measurable distal rank exactly two.
The first three witnesses are rigid along the same set
$2S=\{2n:n\in S\}$.
\end{mainthm}

\heading{Limits of powers.}
The construction gives more. In the first three systems the
powers along $S$ converge strongly on $L^2$ to the operator of
a fiber involution. In each distal example the quotient by that
involution is precisely the Kronecker factor. In the fourth
system there is a commuting
fiber flip with Koopman operator $V$ such that, writing $U=U_T$,
\begin{equation}\label{eq:announced}
 \lim_{\substack{n\to\infty\\ n\in S}} U^n
   = V\left(\tfrac58 I+\tfrac3{16}(U+U^{-1})\right)
                   \qquad\text{in the weak operator topology}.
\end{equation}

In the measurable constructions we take invariant conull models,
so that \eqref{eq:zero} can be read literally. The event is fixed
for all $n\in S$ in each system; the four systems do not have to
share a probability space. In \eqref{eq:open} the returning point
may depend on $n$. In particular the compact event in part~(2b)
has empty interior.

\heading{Sharpness and the order of quantifiers.}
Disjointness at one time gives $\mu(A)\le1/2$. For a fixed $S$
satisfying (1) there is even a strict gap uniform over witnesses.
Fix $n_0\in S$. By a cycle of length $2n_0$ with $q(n)=n$, some
$2kn_0$ belongs to $S$. Along the $2k+1$ points
$x,T^{n_0}x,\ldots,T^{2kn_0}x$ the indicator of $A$ cannot be
one at adjacent indices, including the last and first. Integrating
the bound of $k$ ones yields $\mu(A)\le k/(2k+1)$. Thus $1/2$
is sharp as $S$ varies; one must allow the set of times to depend
on $\eta$.

\heading{Some consequences.}
Every ordinary polynomial integer-valued on $\Z$ and vanishing
at $0$ belongs to $\cA$. Thus every finite coloring admits
arbitrarily long monochromatic arithmetic progressions with
common difference in $S$: take $q_i(n)=in$. The same holds for
colorings of $\N$. In fact Section~\ref{sec:assembly} gives a
version for commuting transformations, with a single parameter
$n\in S$ for a finite list of vector-valued polynomials.

The distal rank in the theorem cannot be decreased. For any
finitely many circle eigenvalues, apply \eqref{eq:open} with
$q(n)=n$ to a small neighborhood of the identity in the closure
of the cyclic group generated by their tuple. Along suitable
$n\in S$ their $n$th powers are simultaneously arbitrarily
close to $1$. In a system of discrete spectrum one can
approximate $\ind_A$ in $L^2$ by a finite sum of eigenfunctions,
so $\|\ind_A\circ T^n-\ind_A\|_2$ can be made arbitrarily small.
This gives a positive overlap if $\mu(A)>0$. Compare the rotation
model of Halmos and von Neumann \cite{HvN}.

There is also a limit on how far the mixing requirement can be
pushed. A lightly mixing system satisfies
$\liminf_{n\to\infty}\mu(A\cap T^{-n}B)>0$ for all positive-measure
$A,B$, so it cannot witness \eqref{eq:zero}. Part~(2d) shows
that this obstruction disappears for mild mixing, even for a
single event tested against itself. Compare Adams \cite{Adams}
on light mixing restricted to collections of sets.

\subsection{Background}

\heading{Separating two notions of recurrence.}
A monochromatic pair at a distance in $S$ in every finite
coloring is the combinatorial form of topological recurrence.
The measurable version asks for such a pair inside every subset
of $\Z$ of positive upper Banach density. See
\cite{Fur77,Fur,FW78,HKM} for the correspondences.

At the 1985 Arcata conference, Bergelson proposed a general
principle relating colorings to density \cite[Conjecture~4.12,
p.~84, and the remark on pp.~84--85]{Ber87}. Let $\mathcal F$
be a family of finite subsets of $\Z$ closed under all integer
translations. Bergelson conjectured that if every finite coloring
of $\N$ admits a monochromatic member of $\mathcal F$, then every
subset of $\N$ of positive upper asymptotic density contains a
member of $\mathcal F$. K\v{r}\'{\i}\v{z} \cite[p.~145]{Kriz}
disproved this conjecture even when every member of $\mathcal F$
has just two elements.

K\v{r}\'{\i}\v{z} treated these pairs as the edges of a graph on
$\Z$. He constructed a shift-invariant graph of infinite chromatic
number with an independent set $A$ whose density along the
intervals $[-N,N]$ is arbitrarily close to $1/2$.
To see the counterexample on $\N$, note that reflection
$n\mapsto 1-n$ preserves adjacency. A finite proper coloring of
$\N$ would therefore give one of $\Z$ by using disjoint palettes
on the two half-lines. Moreover, at least one of $A\cap\N$ and
$(1-A)\cap\N$ has positive upper asymptotic density, and both
are independent.

Furstenberg had earlier posed the two-element case in an
equivalent form \cite[Ch.~3, \S6, p.~76, after the corollary to
Theorem~3.20]{Fur}: if $A\subseteq\Z$ has positive upper Banach
density, must $A-A$ contain $B-B$ for some syndetic set $B$?
K\v{r}\'{\i}\v{z}'s construction answers this question in the
negative as well. Indeed, for the independent set $A$ above,
$B-B\subseteq A-A$ would make $B$ independent, since adjacency
depends only on differences. If $B$ were syndetic, finitely many
translates of $B$ would cover $\Z$ and hence give a finite proper
coloring, a contradiction.

See Ruzsa \cite{Ruz} for the difference-set formulation and
McCutcheon \cite{McC} for the passage to probability-preserving
systems. Griesmer \cite[Theorem~1.2]{Gri25} gave an exposition and
obtained the separation inside $E-E$ for every infinite
$E\subseteq\Z$. Liu, Wu, Yang and Zhang \cite{LWYZ} proved
a separation in every infinite discrete abelian group.

There are two distinct ways to refine such a separation. One
can ask that the positive conclusion concern longer and more
complicated patterns. Or one can prescribe dynamical properties
of the system giving the negative conclusion. In
Theorem~\ref{th:main} both restrictions are in force. In
particular we do not construct four sets of good parameters
and take their union: the other three sets could each destroy
the avoidance in a given system.

\heading{The time functions.}
The polynomial van der Waerden and Szemer\'edi theorems of
Bergelson and Leibman \cite{BL} allow unrestricted parameters;
see also \cite{HSYtop} for polynomial patterns in piecewise
syndetic sets. Even for linear progressions it matters how many
returns are required \cite{FLW}. Griesmer \cite{Gri24} constructed
a set of $2$-recurrence whose squares fail even single measurable
recurrence. Our question has a different order of quantifiers:
we prescribe one set $S$ and require a single parameter in $S$
to work simultaneously for all the functions in any given
finite list.

The classical IP recurrence theorem of Furstenberg and
Katznelson \cite{FK} and its polynomial extensions
\cite{BFM,BM00} allow one to look for return times among the
finite sums of any given infinite sequence. Passing to carefully
chosen finite sums also addresses the main difficulty with
generalized polynomials: taking integer parts need not respect
differencing. For this development see
\cite{BHKM,McFVIP,BMc,ZK}. In particular, for every finite
family of admissible generalized polynomials the return set in
\cite[Theorem~1.1]{ZK} meets the finite sums of every infinite
sequence of positive integers. Here only certain finite sums
will be usable: we have to prescribe their digit parities up
to an error small enough for all the witnesses.

Another line of work studies generalized polynomial returns
under mixing hypotheses. See Zhang and Zhao \cite{ZZ} on weakly
mixing minimal systems, and McCutcheon and Quas \cite{MQ} and
Cao and Zhao \cite{CaZh} on the measurable and topological
forms of mild mixing, respectively. A generalized polynomial
van der Waerden theorem is proved in \cite[\S4]{CaZh}. In our
result no mixing assumption is made on the systems in the
positive assertion. Mild mixing is a property of one of the
systems witnessing the negative assertion.

\heading{Where the failure occurs.}
Katznelson's question \cite{Kat} asks what happens if the
open-set tests themselves are restricted to rotations. For
nilsystems and skew products see \cite{HKM,GKR}; for recent
developments on colorings and multiple recurrence see
\cite{Alw,Green,finite,four}. Our set passes the open-set test
in every minimal system. In a fixed minimal nilsystem
with Haar measure the open-set and measurable tests agree for
each fixed finite list of times in the sense of
\cite[Corollary~4]{FarNil}; in particular such a system cannot
witness \eqref{eq:zero}. Passing to a distal skew product changes
the answer. The torus example will have this distinction within
one strictly ergodic system, between its nonempty open sets and
a compact set of nearly half the measure.

For the interaction of rigidity and nonrecurrence see
\cite{BDJLR,Gri19,Ack}. The distinction between weak and mild
mixing goes back to Furstenberg and Weiss \cite{FWMix}. The
spectral requirement in part~(2d) uses the Hilbert-space
notion of $p$-generation in \cite[\S3]{FMZ}, rather than
generation of the measurable algebra. In our example the
limiting operator is even onto. It is important here that
excluding rigidity along the chosen times is not sufficient:
mild mixing has to exclude a rigid vector along \emph{every}
sequence tending to infinity.

The choice of sequence in \eqref{eq:announced} matters.
We obtain an invertible weak limit along the very times that
give no return, not merely along a separate sequence of tower
heights. Thus the same $S$ that forces the open-set patterns
also determines the ultrafilters in part~(2d).

\subsection{How one set serves all four constructions}

At one scale we seek a finite set $D$ of positive integers.
For every dilation $P$ and every test of bounded complexity,
some $n\in PD$ should work in the coloring problem. At the same
time, addition of \emph{every} $d\in D$ should reverse a binary
label at the \emph{same} large set of inputs. Even an excellent
estimate separately for each $d$ would not do: the number of
differences is not controlled by the allowed loss in measure.

Sections~\ref{sec:expr}--\ref{sec:phases} separate these two
quantifiers. We attach a pattern of digit parities to each
summand of a finite sum. A coloring argument with set-polynomials
lets us prescribe their combined pattern up to a small error.
A second use of that argument makes the rounding identities
exact on all unions of disjoint blocks. Both steps are uniform
in the real coefficients. Section~\ref{sec:majority} then uses
a single majority test, with error measured on every dyadic
interval at once. Section~\ref{sec:assembly} passes to minimal
systems and leaves us free to choose the dilations.

The odometer reads the labels on its successive digits. The
torus system reads smooth approximations to them on tiny
intervals, using separate times to ensure unique ergodicity
(Sections~\ref{sec:odo}--\ref{sec:half}). Section~\ref{sec:shift}
explains a restriction on the admissible times. Finally we
place the labels on columns of two towers
(Sections~\ref{sec:tower}--\ref{sec:mild}). Moving a column
by one level can destroy rigidity. We do this in two ways:
the displacement is constant on entire copies of the label
pattern in one construction, and has controlled pair
frequencies within copies in the other. A single restriction
on the avoiding event absorbs both signs of the one-level error.

\heading{Provenance.}
Sohail Farhangi proposed the problems and directed the project.
The arguments and exposition were developed with ChatGPT and
OpenAI Codex. The paper incorporates earlier work in this
project on single recurrence, odometer extensions and shifted
linear tests. All of the constructions are given here.
No independent human review is claimed.

\section[Admissible times]{Admissible times and their finite alternatives}
\label{sec:expr}

\begin{definition}[Admissible generalized polynomials]\label{def:agp}
Let $\cG$ be the ring of integer-valued functions on $\Z$
generated by $\Z[n]$ and closed under
\[
 (p_1,\ldots,p_k)\longmapsto
     \left\lfloor\sum_{\ell=1}^k a_\ell p_\ell\right\rfloor,
 \qquad a_\ell\in\R.
\]
Let $\cA$ be the smallest ideal of $\cG$ containing $n\mapsto n$
and closed under the operations
\[
 (p_1,\ldots,p_k)\longmapsto
 \left\lfloor\theta+\sum_{\ell=1}^k a_\ell p_\ell\right\rfloor,
 \qquad 0<\theta<1,\quad a_\ell\in\R,\quad p_\ell\in\cA .
\]
In particular the ideal rule permits an arbitrary, possibly
discontinuous, factor in $\cG$. This is the one-variable
convention of \cite[\S2]{BHKM} and \cite[Definition~4.24]{ZK}.
\end{definition}

All members of $\cA$ vanish at zero. Conversely every
\emph{ordinary} polynomial integer-valued on $\Z$ and vanishing
at zero belongs to $\cA$: round its real linear combination of
positive powers of $n$ by the shifted floor with $\theta=1/2$.
Merely requiring $q(0)=0$ would not do. For irrational $\alpha$,
$\lfloor\alpha n\rfloor+\lfloor-\alpha n\rfloor$ vanishes at
zero and equals $-1$ elsewhere. Even a two-point cycle rules
out the desired conclusion for that function. See \cite[Proposition~8]{FarNil}
for a finite-cycle criterion.

Use $\rnd{x}=-\lfloor 1/2-x\rfloor$ (ties down) and
$\dist{x}=\min_{m\in\Z}|x-m|$. A \emph{centered expression} in
the integer variable $t$ is built from $t$ and $0$ by real
linear combinations, products and $P\mapsto\rnd{P}$. Its value
can be real, but its value at zero is always zero. For clarity
we distinguish the expression from the function it defines.
A degree \emph{bound} starts at one for $t$ and zero for $0$,
takes the maximum under addition and the sum under products,
and is unchanged under scaling and rounding. When counting
roundings in an expression, repeated occurrences count separately.

\begin{lemma}[Finite candidates]\label{le:candidates}
For every finite family $q_i\in\cA$ there are finite lists
$\cL_i$ of integer-valued centered expressions, a finite list
$\cH$ of real centered expressions and a number $\tau>0$ such
that for every $t\in\Z$,
\begin{equation}\label{eq:candidates}
  \big(\dist{H(t)}<\tau\text{ for all }H\in\cH\big)
  \ \Longrightarrow\
  q_i(t)\in\{P(t):P\in\cL_i\}\quad\text{for all }i .
\end{equation}
\end{lemma}

\begin{proof}
We include the reduction from \cite[Lemma~6]{FarNil}; compare
\cite[Theorem~4.6]{BHS}. First, every $g\in\cG$ is everywhere given by one of
finitely many expressions $c+P(t)$, $c\in\Z$ and $P$ centered
and integer-valued. This holds for ordinary polynomials and is
preserved by sums and products, since
\[
 (c+P)(c'+Q)=cc'+(cQ+c'P+PQ).
\]
For a floor of a real linear combination of such candidates the
argument is $b+F(t)$, where $b$ is real and $F$ is centered.
Use
\[
 \lfloor b+F(t)\rfloor
 =\rnd{F(t)}+\lfloor b+F(t)-\rnd{F(t)}\rfloor .
\]
The last integer ranges over a finite set, since the centered
fractional part has modulus at most $1/2$.

Now start the admissible induction with $t$, and carry along
all earlier phase tests when applying an operation. For sums
and differences use all sums and differences of candidates.
For the ideal rule multiply each centered candidate $Q$ by
each $c+P$ above; $cQ+PQ$ is centered. Finally, for the shifted
floor in Definition~\ref{def:agp}, form every possible centered
argument $F=\sum a_\ell P_\ell$. Require additionally
$\dist{F(t)}<\min(\theta,1-\theta)$. This bound is at most $1/2$,
and it implies $\lfloor\theta+F(t)\rfloor=\rnd{F(t)}$.
Pool all the requirements and use the smallest
tolerance (or $1$ if there are none). We need not decide which
candidate is correct at a particular integer.
\end{proof}

\begin{example}\label{ex:branches}
Consider
\[
 n,\qquad n\lfloor\alpha n\rfloor,\qquad
 \left\lfloor\tfrac13+\beta n\lfloor\alpha n\rfloor
                  +\gamma\rnd{\sqrt2 n}\right\rfloor .
\]
The nearest integer with the tie convention above is admissible
by negating a shifted floor. For $s=0,1$ put
$P_s(n)=n\rnd{\alpha n}-sn$ and
$H_s(n)=\beta P_s(n)+\gamma\rnd{\sqrt2 n}$. The second time is
$P_0(n)$ or $P_1(n)$. When $\dist{H_s(n)}<1/3$ for both $s$,
a monochromatic pattern with offsets
$n,P_0(n),P_1(n),\rnd{H_0(n)},\rnd{H_1(n)}$ contains the required
one. We will find the larger pattern without choosing a branch.
\end{example}

\section[Prescribing a parity pattern]{Polynomial colorings with prescribed parities}
\label{sec:masks}

Our directions will be sums of a selection of integers. Think of
each summand as having a pattern of odd digits. Without carries,
the pattern of the sum is the symmetric difference of the
patterns of the summands. We first arrange a monochromatic
configuration with a prescribed pattern up to a small error.
The integers themselves will be chosen only in
Section~\ref{sec:majority}.

\subsection{Dyadic masks}

Write $\Om=[0,1)$ with its dyadic partitions, taking all intervals
half-open. At depth $h$ the cells have length $2^{-h}$. A
\emph{mask} is a union of cells at some finite depth. Addition
of masks means symmetric difference, written $\sd$.
For a mask $E$ define its cost by
\[
       \omega(E)=\inf\left\{\sum_{\ell=1}^b |I_\ell|^{1/8}:
                 E=I_1\sd\cdots\sd I_b,\quad I_\ell
                        \text{ dyadic intervals}\right\}.
\]
The empty representation is allowed. Concatenation shows that
$\omega(E\sd F)\le\omega(E)+\omega(F)$. We have $\omega(E)\ge|E|$,
where $|\cdot|$ is length, and $\omega(\Om)=1$. The representation
need not use cells of a single depth. In particular we may keep an
old representation even after refining the partition.

\begin{lemma}[A graph for each target]\label{le:graph}
For every mask $v$, $\delta>0$ and $r\ge1$ there is a finite
graph of chromatic number greater than $r$, with masks $v_i$
assigned to the vertices, such that
\[
                      \omega(v_i\sd v_j\sd v)<\delta
                              \quad\text{on every edge }ij .
\]
\end{lemma}

\begin{proof}
Write $v$ as a union of $b$ cells at depth $h$. Subdivide each
of these into $M$ equal subcells, using the same numbering from
$1$ to $M$, where $M>2r$ is a power of two. Set $a=M/2-r$.
The vertices are the $a$-subsets of $\{1,\ldots,M\}$ and
disjointness defines the edges. By Lov\'asz's theorem \cite{Lov}
the chromatic number is $M-2a+2=2r+2$.
Label a vertex $J$ by the mask selecting the subcells indexed
by $J$ in each of the $b$ cells. For disjoint $I,J$ the mask
$v_I\sd v_J$ misses exactly $2r$ subcells per cell of $v$ and
contains nothing outside $v$. Its error costs at most
$2rb(2^{-h}/M)^{1/8}$, less than $\delta$ for large $M$.
For $v=\varnothing$ all labels can be empty.
\end{proof}

\subsection{Polynomials on finite subsets}

Write $[M]=\{1,\ldots,M\}$ and let $\Fin(I)$ denote all finite
subsets of $I\subseteq\N$, including the empty set. For an additive
abelian group $G$ a \emph{set-polynomial} of degree at most $d$
with zero constant term has the form
\begin{equation}\label{eq:setp}
   p(F)=\sum_{\substack{\varnothing\ne J\subseteq F\\ |J|\le d}}a_J,
                 \qquad a_J\in G,\quad F\in\Fin(I).
\end{equation}
The actual degree of a nonzero map is the largest $s$ with some
$a_J\ne0$ for $|J|=s$. Its \emph{leading array} is the full indexed
family $(a_J)_{|J|=s}$. For example, over the integers
\[
       \left(\sum_{i\in F}u_i\right)^2
       =\sum_{i\in F}u_i^2+
         2\!\!\sum_{\substack{i,j\in F\\i<j}}u_i u_j.
\]
In a ring, products add the degree bounds: monomials indexed by
$J,J'$ contribute a term indexed by $J\cup J'$.

Inclusion-exclusion gives
$a_J=\sum_{D\subseteq J}(-1)^{|J|-|D|}p(D)$. For $p(\varnothing)=0$,
condition \eqref{eq:setp} is equivalent to
\begin{equation}\label{eq:diff}
 \sum_{D\subseteq J}(-1)^{|J|-|D|}p(F\cup D)=0
                   \quad(F\cap J=\varnothing,\ |J|=d+1).
\end{equation}
Indeed each term of \eqref{eq:setp} misses some index in $J$ and
cancels. Conversely further differences of zero are zero, so
inversion at the empty set kills every coefficient of order
greater than $d$.

A \emph{block} is a finite nonempty set of indices. Write $B<C$
if $\max B<\min C$. Restriction to successive blocks $B_1<B_2<\cdots$
means replacing $p(F)$ by $p(\bigcup_{i\in F}B_i)$. It cannot
increase degree: each surviving monomial now requires at most
as many blocks as it formerly required indices. For fixed $D$
and variable $F$ disjoint from it,
\begin{equation}\label{eq:mixed}
               p(D\cup F)-p(D)-p(F)
\end{equation}
has degree at most $d-1$ in $F$ for $d\ge1$, since every term
left uses at least one index in $D$.

Given masks $v_i$ on the indices put
$\lab(F)=\mathop{\triangle}_{i\in F}v_i$ and
$\lab(\varnothing)=\varnothing$. When restricting to blocks, give
each block $B$ the mask $\lab(B)$. Disjointness of the blocks
makes this convention consistent under repeated restriction.

\subsection{A polynomial coloring lemma}\label{sec:pet}

We use polynomial exhaustion induction in the spirit of
Bergelson and Leibman \cite{BL,BLset}. The auxiliary graph
lets us force a particular label, even though we cannot
predict which two vertices will have the same color.

\begin{lemma}\label{le:pet}
Suppose every mask occurs infinitely often among $v_1,v_2,\ldots$.
Let $\cP$ be a finite family of zero-constant set-polynomials
on $\Fin(\N)$ with values in $G$. Fix $r\ge1$, a target mask $v$,
a tolerance $\delta>0$ and a tail of indices. There are a finite
test set $X\subset G$ and a finite list of nonempty subsets of
the tail such that for every $r$-coloring of $X$, some listed $F$
and some $x\in X$ satisfy
\begin{equation}\label{eq:pet}
 \begin{gathered}
 \{x\}\cup\{x+p(F):p\in\cP\}\subseteq X
                    \quad\text{is monochromatic},\\
 \omega(\lab(F)\sd v)<\delta .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Discard zero maps. With the degree bound fixed, record the number
of distinct leading arrays at each positive degree, starting
with the highest degree. Induct on this vector, the \emph{type},
in lexicographic order. The order is well founded since the
length is fixed. For the empty family, use $X=\{0\}$ and a
singleton of label $v$ in the tail.

\heading{The reduction.}
Choose $p_*$ of least positive degree $s$. Given finitely many
old sets $D$, pass to a fresh tail beyond all of them, using
the new family
\begin{equation}\label{eq:pivot}
 q_{p,D}(F)=p(D\cup F)-p(D)-p_*(F),\qquad p\in\cP .
\end{equation}
These maps vanish at the empty set and their family has strictly
smaller type. Indeed, above degree $s$, \eqref{eq:mixed} shows
that leading arrays are merely restricted to the new tail,
independently of $D$. If one vanishes or two coalesce, the first
such loss lowers the type. If there is no such loss, at degree $s$
the restricted arrays are translated by the negative of the
restricted pivot array. The pivot class disappears. Different
choices of $D$ cannot split any leading class, and the argument
also covers a pivot vanishing on the new tail.

\heading{The finite sets.}
Choose the graph of Lemma~\ref{le:graph} for $v,r$ and error
$\delta/2$. Enumerate its vertices $0,\ldots,m$ with labels $w_i$;
we have $m\ge1$. At step $j$ we produce $X_j$ and an upper bound
on indices used, both independent of the coloring. For any
coloring $\chi$ of $X_j$, either \eqref{eq:pet} holds within the
bounds already, or we have a center $x_j$, successive blocks
$E_1<\cdots<E_j$ in the specified tail and colors $c_0,\ldots,c_j$
proper on the induced graph so far. Writing
$D_{ij}=E_{i+1}\cup\cdots\cup E_j$ and $D_{jj}=\varnothing$,
we require
\begin{align}
 \omega(\lab(E_h)\sd w_h\sd w_{h-1})&<\delta/(2m)
                            &&(1\le h\le j),\label{eq:increment}\\
 \chi(x_j+p(D_{ij}))&=c_i
                            &&(0\le i\le j,\ p\in\cP),\label{eq:center}
\end{align}
with every displayed point in $X_j$. Start at $X_0=\{0\}$,
$x_0=0$.

Given $X_{j-1}$, take as $D$ \emph{every} subset of the bounded
part of the previously used tail, including $\varnothing$.
Apply the outer induction hypothesis to \eqref{eq:pivot} on a
fresh tail with target $w_j\sd w_{j-1}$, error $\delta/(2m)$ and
$r^{|X_{j-1}|}$ colors. Let $Y$ be its finite test set and
$\cL$ its finite list of blocks. Set
\[
 X_j=X_{j-1}+Y+\big(\{0\}\cup\{-p_*(E):E\in\cL\}\big)
\]
and increase the index bound to include all the blocks in $\cL$.
For an $r$-coloring $\chi$ of $X_j$, color $y\in Y$ by the vector
$(\chi(y+u))_{u\in X_{j-1}}$. We get $z\in Y$ and $E_j\in\cL$
satisfying \eqref{eq:increment} at $j$, with $z+q_{p,D}(E_j)\in Y$
and
\[
       \chi(z+u)=\chi(z+q_{p,D}(E_j)+u)
         \quad(u\in X_{j-1},\ p\in\cP,\ D\text{ as above}).
\]
This also holds for discarded zero maps.

Apply the preceding stage to $u\mapsto\chi(z+u)$ on $X_{j-1}$.
An earlier success translates by $z$. Otherwise keep the earlier
blocks and colors and put
\[
      x_j=z+x_{j-1}-p_*(E_j),\qquad c_j=\chi(x_j).
\]
For $i<j$, using $D=D_{i,j-1}$, we have
\[
       x_j+p(D\cup E_j)
               =z+q_{p,D}(E_j)+\big(x_{j-1}+p(D)\big).
\]
The parenthesized point is in $X_{j-1}$, so the vector-color
identity gives \eqref{eq:center} and membership in $X_j$.

\heading{Closing an edge.}
If $ij$ is an edge with $i<j$ and $c_i=c_j$, then $F=D_{ij}$
is nonempty and the points in \eqref{eq:pet} have color $c_j$
with $x=x_j$. The intermediate vertex labels cancel, so
\[
 \omega(\lab(F)\sd v)
 \le \omega(w_i\sd w_j\sd v)+
   \sum_{h=i+1}^j\omega(\lab(E_h)\sd w_h\sd w_{h-1})<\delta.
\]
Otherwise the coloring remains proper, which is impossible at
$j=m$. Take $X=X_m$ and all the nonempty subsets of the bounded
part of the original tail as our finite list.
\end{proof}

Our final target will be $\Om$, but the intermediate targets
$w_j\sd w_{j-1}$ need not approximate $\Om$: consecutive
vertices in the enumeration need not be adjacent. This is why
we proved the lemma for every target.

\begin{cor}[Uniformity in the coefficients]\label{cor:uniform}
Given $r,k,d\ge1$, a mask $v$ and $\delta>0$, there is a finite
list $v_1,\ldots,v_M$ such that for every abelian group $G$,
every family of at most $k$ zero-constant set-polynomials of
degree at most $d$ on $\Fin([M])$ with values in $G$, and every
$r$-coloring of $G$, the conclusion \eqref{eq:pet} holds for
some nonempty $F\subseteq[M]$. Once the family is specified,
a finite $X\subseteq G$ suffices for all colorings.
\end{cor}

\begin{proof}
Repeat every mask infinitely often. In the free abelian group
on symbols $e_{i,J}$, $1\le i\le k$, $J\subset\N$ with
$1\le|J|\le d$, apply Lemma~\ref{le:pet} to
\[
               p_i(F)=\sum_{\substack{\varnothing\ne J\subseteq F\\
                                             |J|\le d}}e_{i,J}.
\]
Let $M$ bound all indices in the resulting list of blocks.
Send $e_{i,J}$ to the corresponding actual coefficient for
$J\subseteq[M]$, and to zero otherwise, padding missing polynomials
with zeros. Pull the coloring back under this homomorphism and
project the resulting pattern. Its index set and label are
unchanged. The image of the finite test set works.
\end{proof}

\section[Rounding on all unions]{Making nested rounding exact on all unions}
\label{sec:phases}

Corollary~\ref{cor:uniform} gives simultaneous approximation with
a prescribed label. Given $k,d\ge1$, $v$ and $\xi,\gamma>0$,
we can choose a finite list of masks such that for any $k$ real
zero-constant set-polynomials $p_\ell$ of degree at most $d$ on
its indices, some nonempty $F$ satisfies
\begin{equation}\label{eq:onephase}
 \omega(\lab(F)\sd v)<\xi,\qquad
        \dist{p_\ell(F)}<\gamma\quad(1\le\ell\le k).
\end{equation}
Indeed reduce the coefficients modulo one, take $G=\T$ and color
the circle by intervals of length less than $\gamma$. Since
the center and all its translates lie in the same interval,
the asserted estimates follow.

\begin{lemma}[Simultaneous control on unions]\label{le:unions}
Given desired masks $w_1,\ldots,w_M$, $\xi,\gamma>0$ and
$k,d\ge1$, there is a finite input list of masks such that for
any $k$ real zero-constant set-polynomials $p_\ell$ of degree at
most $d$ on the input indices, one can find successive blocks
$B_1<\cdots<B_M$ with
\begin{align}
      \omega(\lab(B_i)\sd w_i)&<\xi&& (1\le i\le M),\label{eq:labels}\\
      \left\|p_\ell\left(\bigcup_{i\in F}B_i\right)\right\|_{\T}
           &<\gamma &&(F\subseteq[M],\ 1\le\ell\le k).\label{eq:unions}
\end{align}
\end{lemma}

\begin{proof}
Concatenate $M$ input lists from \eqref{eq:onephase}, the $i$th
with target $w_i$, errors $\xi,\gamma/M$, degree bound $d$ and
$k2^{i-1}$ tests. When the polynomials have been supplied, choose
one block from each list in order. At step $i$ test
\[
              E\longmapsto p_\ell(D\cup E)-p_\ell(D)
\]
for every $\ell$ and every union $D$ of earlier chosen blocks.
These are zero-constant set-polynomials in the new indices
of degree at most $d$. For any union in \eqref{eq:unions}, add
its selected blocks in order. At each addition the value changes
by less than $\gamma/M$ modulo one. The triangle inequality gives
the result, also for the empty union.
\end{proof}

\begin{lemma}[Rounding]\label{le:round}
Let $p$ be a real zero-constant set-polynomial of degree at most
$d$ on a finite index set. If $\dist{p(F)}<2^{-(d+1)}$ for
every subset $F$, then $F\mapsto\rnd{p(F)}$ is an integer
zero-constant set-polynomial of degree at most $d$.
\end{lemma}
\begin{proof}
In \eqref{eq:diff} the sum for $p$ vanishes. After rounding it
is an integer of absolute value strictly less than
$2^{d+1}2^{-(d+1)}=1$. Thus it still vanishes. The empty value
is zero and inversion gives integer coefficients.
\end{proof}

For degree one, sufficient accuracy on all unions makes nearest
integers additive on disjoint unions. Control on individual
blocks alone would not justify even that first step.

\begin{prop}[Uniform coloring lemma]\label{pr:color}
Fix $r,k,d\ge1$, $b\ge0$, a target $v$ and $\delta,\tau>0$.
There is a finite list of masks $v_1,\ldots,v_N$ with the
following property. Supply integers $a_1,\ldots,a_N$, a dimension
$u\ge1$, at most $k$ maps $Q:\Z\to\Z^u$ whose coordinates are
integer-valued centered expressions, and at most $k$ real centered
tests $H$. The degree bounds are at most $d$ and there are at
most $b$ roundings in all coordinates and tests together. Put
$x(F)=\sum_{i\in F}a_i$. In every $r$-coloring of $\Z^u$ we can
find $\varnothing\ne F\subseteq[N]$ and $y\in\Z^u$ with
\begin{equation}\label{eq:uniform}
 \begin{gathered}
 \omega(\lab(F)\sd v)<\delta,\qquad
             \dist{H(x(F))}<\tau\quad\text{for all tests},\\
 \{y\}\cup\{y+Q(x(F)):Q\text{ supplied}\}
                       \quad\text{monochromatic}.
 \end{gathered}
\end{equation}
\end{prop}

\begin{proof}
\emph{Plan the lists backwards.}
Choose $W_{b+1}$ by Corollary~\ref{cor:uniform} with $r,k,d$,
target $v$ and error $\delta/2$. For $i=b+1,b,\ldots,1$ let $M_i$
be the length of $W_i$ and apply Lemma~\ref{le:unions} with
desired labels $W_i$, bounds $k,d$ and tolerances
\[
             \xi_i=\frac{\delta}{2(b+1)M_i},
       \qquad \gamma=\min\{\tau,2^{-d-2}\}.
\]
Call the resulting input list $W_{i-1}$. Take $W_0$ as the
list in the assertion. Neither the coefficients nor the
dimension has been specified.

\emph{Choose the blocks forwards.}
Start from the supplied additive function $x$. At each step use
the current prescribed list $W_{i-1}$ to label the current index
set. We will account separately for the errors between these
prescribed labels and the original ones. Process the roundings
from the inside out, one at each of the first $b$ steps, using
zero tests at spare steps. Immediately before its rounding the
argument, as a function of the current unions, is a real
set-polynomial of degree at most $d$ with zero empty value.
Indeed inner roundings have already become exact set-polynomials,
and the remaining operations are sums, products and scaling.
Use Lemma~\ref{le:unions} on this argument and restrict to the
resulting blocks. Lemma~\ref{le:round} makes this rounding an
exact set-polynomial on all new unions. Further restrictions
preserve this assertion.

After these $b$ steps each test $H$ is polynomial on the current
unions. At step $b+1$ use all of them in Lemma~\ref{le:unions}.
Now each vector $Q$ gives a set-polynomial with values in
$\Z^u$: coordinatewise inversion gives integer coefficients
since the values are integral. Apply Corollary~\ref{cor:uniform}
with the final labels $W_{b+1}$. It gives the color pattern and a
nonempty union of target cost error $<\delta/2$.

\emph{Return to the original indices.}
At stage $i$ replacing any selection of the $M_i$ prescribed
masks by their block labels changes its symmetric difference by
cost at most $M_i\xi_i$. Pull the selected union back through the
successive restrictions. It stays nonempty, its values of all
the expressions stay the same, and the additional error is at
most $\sum_{i=1}^{b+1}M_i\xi_i=\delta/2$. This proves
\eqref{eq:uniform}.
\end{proof}

\section[One majority test]{Reversing a binary label in all the selected directions}
\label{sec:majority}

At depth $h$ write $N=2^h$ and number the cells in order. Let
$\sigma_1,\ldots,\sigma_N$ be independent uniform signs. For a
union of these cells write $Z_I$ for the sum over the cells in $I$.

\begin{lemma}\label{le:maj}
For every $\eps>0$ there exist $H>0$ and $\lambda>0$ such that
for all sufficiently large $h$ a proportion greater than $1-\eps$
of sign vectors satisfy
\begin{equation}\label{eq:major}
      |Z_\Om|>\lambda\sqrt N,\qquad
      |Z_I|\le H\sqrt N\,|I|^{1/8}
             \quad\text{for every dyadic }I\text{ of depth }\le h .
\end{equation}
If $2H\delta<\lambda$, each such vector reverses the sign of its
total sum whenever all signs except those on $E$ are flipped,
where $E$ has a representation of cost $<\delta$ using intervals
of depths at most $h$.
\end{lemma}

\begin{proof}
For $b=N|I|$, expanding gives
$\EE Z_I^4=b+6\binom{b}{2}\le3b^2$, since only monomials in
which every sign occurs an even number of times survive. Hence
\[
  \mathbb P\{|Z_I|>H\sqrt N\,|I|^{1/8}\}
                     \le 3H^{-4}|I|^{3/2}.
\]
Summing over all depths costs at most
$3H^{-4}\sum_{a\ge0}2^{-a/2}$, made smaller than $\eps/2$
by choosing $H$ large. The largest point probability of the total
sum is $2^{-N}\binom N{N/2}=O(N^{-1/2})$ by Stirling's formula.
Consequently $\mathbb P\{|Z_\Om|\le\lambda\sqrt N\}=
O(\lambda+N^{-1/2})$, which is less than $\eps/2$ for small
$\lambda$ and then large $N$.

Write $E=I_1\sd\cdots\sd I_b$ with
$\sum_a|I_a|^{1/8}<\delta$. Cancel duplicates in pairs and
process the remaining intervals in order of decreasing length.
On each new interval the indicator of the preceding symmetric
difference is constant, since dyadic intervals are nested or
disjoint. Thus toggling the interval adds or subtracts its
indicator. It follows from \eqref{eq:major} that
\[
                  |Z_E|\le\sum_a |Z_{I_a}|<H\delta\sqrt N
\]
(with the empty case immediate). The new total is
$-Z_\Om+2Z_E$, of opposite sign to $Z_\Om$.
\end{proof}

A list of maps $q_i:\Z\to\Z^u$ with coordinates in $\cA$
is \emph{covered} by $(k,d,b,\tau)$ if it admits lists as in
Lemma~\ref{le:candidates}, with at most $k$ vector candidates
in total, at most $k$ real tests, degree bounds at most $d$,
at most $b$ occurrences of rounding altogether and tolerance
at least $\tau$. Any finite list is covered for some bounds:
apply the lemma to all coordinates and take Cartesian products
of the candidate lists for each vector, retaining every test.
No bound on the real coefficients is imposed.

\begin{prop}[A finite block]\label{pr:block}
Fix $r,k,d\ge1$, $b\ge0$, $\tau>0$ and $0<\eps<1$. There are
a finite nonempty $D\subset\N$, an integer $L\ge2$, a label
$b_0:\{0,\ldots,L-1\}\to\{0,1/2\}$ and $G\subseteq\{0,\ldots,L-1\}$
with the following properties.
\begin{enumerate}
\item For every $P\in\N$, every $r$-coloring of $\Z^u$ and every
list $q_1,\ldots,q_l$ covered by $(k,d,b,\tau)$, some $y\in\Z^u$
and $h\in D$ give a monochromatic pattern
\begin{equation}\label{eq:colored}
                       y,\ y+q_1(Ph),\ldots,y+q_l(Ph).
\end{equation}
\item $|G|>(1-\eps)L$. For every $s\in G$ and every $h\in D$,
\begin{equation}\label{eq:flip}
       0\le s+h<L,\qquad b_0(s+h)-b_0(s)\equiv 1/2\pmod1 .
\end{equation}
\end{enumerate}
\end{prop}

\begin{proof}
Use Lemma~\ref{le:maj} with error $\eps/2$ and take $0<\delta<1$
with $2H\delta<\lambda$. Obtain the list $v_1,\ldots,v_N$ from
Proposition~\ref{pr:color} with target $\Om$. Retain all nonempty
$F\subseteq[N]$ with $\omega(\lab(F)\sd\Om)<\delta$. At least
one exists, by that proposition with zero tests and a constant
coloring. Choose for each retained error an actual representation
of cost below $\delta$. Only now choose a depth $m$ large enough
both for all labels and intervals used in these representations
and for the majority lemma.

Put $M=2^m$ and choose an even radix $B>N$ so large that
$MN/B<\eps/2$. Write $\ind_{v_i}(t)$ for membership of cell
$t$ and put
\[
 L=B^M,\qquad u_i=\sum_{t=1}^M\ind_{v_i}(t)B^{t-1},\qquad
 D=\left\{\sum_{i\in F}u_i:F\text{ retained}\right\}.
\]
Each digit of $h=\sum_{i\in F}u_i$ is in $[0,N]$, with no
carries. The mask of odd digits is exactly $\lab(F)$, which is
nonempty since otherwise its error would cost one. Thus $1\le h<L$.
For a given dilation $P$ use $a_i=Pu_i$ and the candidates and
tests of the given list in Proposition~\ref{pr:color}. It selects
a retained $F$ with $x(F)=Ph$. By \eqref{eq:candidates} the
pattern includes all the required offsets in \eqref{eq:colored}.

For $s=\sum_{t=1}^M s_tB^{t-1}$ with $0\le s_t<B$, let
$\sigma_t=(-1)^{s_t}$. Set $b_0(s)=0$ if $Z_\Om\ge0$ and
$b_0(s)=1/2$ otherwise. Take $G$ to consist of the inputs satisfying
\eqref{eq:major} with $s_t<B-N$ at every digit. Under the uniform
law the signs are independent and fair by evenness of $B$.
Excluding the top $N$ values of each digit costs at most $MN/B$
in proportion, so $|G|>(1-\eps)L$. For every $s\in G$, addition
of \emph{any} $h\in D$ stays in range, has no carry and reverses
just the signs in its mask. Lemma~\ref{le:maj} gives
\eqref{eq:flip} simultaneously, with no factor of $|D|$ in the
error.
\end{proof}

\section[From colors to open sets]{One set of parameters for all admissible families}
\label{sec:assembly}

Choose $\eps_j>0$ with $\sum_{j\ge1}\eps_j<\eta/8$.
At stage $j$ apply Proposition~\ref{pr:block} with
\[
           r=k=d=b=j,\qquad \tau=1/j,\qquad\eps=\eps_j,
\]
writing $D_j,L_j,b_j,G_j$ for its data. These choices are
fixed once and for all. For any positive integers $P_j\to\infty$
define
\begin{equation}\label{eq:S}
                          S=\bigcup_{j\ge1}P_jD_j .
\end{equation}

\begin{prop}[Commuting transformations]\label{cor:vector}
Every choice in \eqref{eq:S} gives part~(1) of
Theorem~\ref{th:main}. More generally, for any $u\ge1$ and finite
list $q_i:\Z\to\Z^u$ with coordinates in $\cA$ the coloring conclusion
holds in $\Z^u$. If $R$ is a minimal $\Z^u$-action, then for every
nonempty open $W$ there are arbitrarily large $n\in S$ with
\[
                W\cap\bigcap_i (R^{q_i(n)})^{-1}W
                                   \ne\varnothing .
\]
For each fixed test, every sufficiently late block supplies such
a parameter.
\end{prop}

\begin{proof}
The finite candidate lists for all the $q_i$ are covered by
the stage bounds for every sufficiently large $j$. So is the
number of colors. Apply \eqref{eq:colored} with $P=P_j$. The
resulting $n=P_jh$ is at least $P_j$. Only integer bounds and
tolerances had to be enumerated.

For the dynamical conclusion compare \cite[Theorem~2.5]{HKM}.
Minimality and compactness give a finite cover by
$(R^w)^{-1}W$, $w\in K\subset\Z^u$. Fix $z$ and color
$a\in\Z^u$ by the first $w$ in a fixed ordering of $K$ with
$R^{a+w}z\in W$. A common color $w$ of $a$ and the $a+q_i(n)$
puts $R^{a+w}z$ in the required intersection.
\end{proof}

A finite set of test points suffices at each successful stage
for a given family and number of colors. Indeed in the compact
product space of colorings the requirements that particular
patterns be monochromatic are open and cover the space. Take a
finite subcover and collect the points used. Translating them
into $\N^u$ gives the same conclusion there, since only the
centers change. For $u=1$ this also proves the open-set assertion
for a minimal continuous map when the time functions are eventually
nonnegative, using a finite cover by inverse images under
nonnegative iterates and coloring the forward orbit.

The parameter $n$ is arbitrarily large, not necessarily each
time value. For instance $q(n)=n(n-2\lfloor n/2\rfloor)$ is
admissible and is zero on even integers and $n$ on odd ones.
On a two-cycle a singleton can return along this function only
at zero output.

\heading{The remaining freedom.}
Write the prescribed odometer as the inverse limit of cycles
of lengths $1=\ell_0\mid\ell_1\mid\ell_2\mid\cdots$ with
$\ell_i\to\infty$, with Haar probability and addition by one.
Select a strictly increasing subsequence $P_j$ of these periods,
requiring
\begin{equation}\label{eq:scales}
             r_j=P_{j+1}/P_j,\qquad L_j/r_j<\eps_j .
\end{equation}
No divisibility of $r_j$ by $L_j$ is assumed. Also impose
\begin{equation}\label{eq:bud}
        P_1>72/\eta,\qquad r_j\ge\max(12,r_*(\zeta_j)),
        \qquad \zeta_j=2^{-j-6},
\end{equation}
where $r_*(\zeta)$ is the threshold from Lemma~\ref{le:word}
in Section~\ref{sec:tower}. Thus
$9\sum_jP_j^{-1}\le18/P_1<\eta/4$. Each restriction on the
next period is just a lower bound. Section~\ref{sec:analytic}
chooses the subsequence to meet these conditions and further
approximation requirements.

\section[The prescribed odometer]{A two-point extension of the prescribed odometer}
\label{sec:odo}

\subsection{Repeating the labels}

Passing to a cofinal subsequence of periods does not alter the
inverse limit. Write $x=(x_0,x_1,\ldots)\in\base$ for the
mixed-radix digits with radices $P_1,r_1,r_2,\ldots$.
For $j\ge1$ the residue modulo $P_{j+1}$ is
$x_0+\sum_{i=1}^jP_ix_i$. The digits are independent uniform
under Haar probability $\lambda$, since each finite initial
string is uniform on its cycle. The map $R_0$ adds one with
carries. The characters from finite cycles span all finite-digit
functions and hence a dense subspace of $L^2$; in particular
the base is ergodic with discrete spectrum.

At a given stage write $r_j=mL_j+a$, $0\le a<L_j$. For $0\le i<mL_j$
put $c_j(i)=2b_j(i\bmod L_j)$ in $\fib$. Set $c_j=0$ on
the remaining $a$ indices. Let $I_j$ be the indices in the
$m$ complete copies with residue in $G_j$. By
\eqref{eq:scales} the unused fraction is less than $\eps_j$.
Inside the complete copies \eqref{eq:flip} applies without a
carry into a neighboring copy. Thus
\begin{equation}\label{eq:repeat}
 \frac{|I_j|}{r_j}>1-2\eps_j,\qquad
 i\in I_j,\ d\in D_j\ \Longrightarrow\
      i+d<r_j,\quad c_j(i+d)-c_j(i)=1\pmod2.
\end{equation}
We will use the stronger information that $i$ and $i+d$ here
belong to the \emph{same complete copy} of length $L_j$.
These are the same words we will place on tower copies.

\subsection{The cocycle and its strong limit}

A continuous two-point cocycle would factor through a finite
cycle. Its skew product would be equicontinuous: two base
points agreeing to sufficiently many digits see identical fiber
increments for all times. We instead use a measurable cocycle
that reads all the digits affected by a carry. For the background
on Morse cocycles see \cite{Keane,FKL} and
\cite[Definition~33]{ELKLR}.

Remove the orbit of the all-maximal string, an invariant null
set, and write $\base'$ for the remainder. Define
\[
 \chi(x)=\sum_{j\ge1}\big(c_j((R_0x)_j)-c_j(x_j)\big)
       \ \text{in }\fib,\qquad Q(x,e)=(R_0x,e+\chi(x)).
\]
Only finitely many digits change at a step on $\base'$; define
$\chi=0$ on the deleted orbit. This is an invertible extension
preserving the product probability $\mu$ of $\lambda$ and the
uniform fiber law. A finite orbit segment changes only finitely
many digits, so on $\base'$
\[
      \chi_n(x)=\sum_{t=0}^{n-1}\chi(R_0^t x)
           =\sum_{j\ge1}\big(c_j((R_0^nx)_j)-c_j(x_j)\big).
\]
Set $A=\{x\in\base':x_j\in I_j\ \text{for all }j\ge1\}
\times\{0\}$. Then $\mu(A)\ge(1-2\sum_j\eps_j)/2>1/2-\eta$.
If $n=P_jd$ and $x_j\in I_j$, adding $n$ changes only $x_j$
and \eqref{eq:repeat} gives $\chi_n=1$. Hence $A$ avoids all
of $S$.

\subsection{Convergence to the flip}

Write $J(x,e)=(x,e+1)$. For a bounded $f$ depending only on the
fiber and a fixed initial string, for every sufficiently large $j$
\[
       \sup_{n\in P_jD_j}\|U_Q^nf-U_Jf\|_2^2
                  \le 8\eps_j\|f\|_\infty^2.
\]
The initial string is fixed, and the flip holds except on a set
of measure at most $2\eps_j$. By density $U_Q^n\to U_J$ strongly
along $S$, since any finite number of blocks is finite. Squaring
a strongly convergent sequence of unitaries gives strong
convergence to the square of the limit, hence rigidity
along $2S$. Invariant functions are fixed by the flip, hence
are base functions and therefore constant.

\begin{lemma}\label{le:kr}
If $U_T^n\to U_J$ strongly along $S$, every eigenfunction of
$U_T$ is fixed by $U_J$.
\end{lemma}
\begin{proof}
Given eigenvalue $\lambda$, use \eqref{eq:open} with $q(n)=n$
on the closure of the cyclic group generated by $\lambda$,
with rotation by $\lambda$. Taking shrinking neighborhoods of
the identity gives $n_i\in S$ tending to infinity with
$\lambda^{n_i}\to1$. Apply the two limits to an eigenfunction.
\end{proof}

The Kronecker factor is the factor generated by the eigenfunctions.
For $Q$ it is exactly the base: flip-invariant functions are base
functions, and the latter are spanned in $L^2$ by the characters
already described.

\section[The analytic witness]{Choosing the same times for a real-analytic skew rotation}
\label{sec:analytic}

Skew rotations of the torus have long provided examples
distinguishing topological from measurable behavior
\cite{Anzai,FurT,FurDistal}. Here the skew rotation must be
strictly ergodic, and its exceptional times have already been
constrained by a prescribed odometer.

We now choose scales satisfying \eqref{eq:scales} for which the
circle in the second coordinate moves by almost a half-turn at
every prescribed time, on a common set of first coordinates of
large measure. A different sequence of times will approximate
one fixed irrational vertical rotation uniformly, ensuring
strict ergodicity.

Let $m$ be Haar measure on $\T$, $\dist{t}$ the distance to
the nearest integer and $\ee(t)=\exp(2\pi i t)$. Set
$\tau=\eta/100$ and $\tau_j=\tau2^{-j}$. Fix an irrational
$\gamma\in\T$. Choose $\alpha,\beta$ with $1,\alpha,\beta$
rationally independent in real lifts, satisfying both
\begin{align}
 &\dist{q\alpha}<\exp(-q^2)
                   \quad\text{for arbitrarily large }q\in\N,
                              \label{eq:fast}\\
 &\{(\ell_i\alpha,\ell_i\beta):i\ge i_0\}
             \text{ dense in }\T^2\quad\text{for each }i_0 .
                              \label{eq:dens}
\end{align}
For a fixed open box from a countable basis and a cutoff $i_0$,
the union of its preimages by multiplication by $\ell_i$, $i\ge i_0$,
is open dense: preimages of one point form finer and finer
grids. For every lower bound on $q$ the union of the open
conditions in \eqref{eq:fast} is dense by the same grid
argument. Apply Baire's theorem and exclude the countably many
nontrivial rational relations. This adapts the rotations to
the given period sequence.

\subsection{Encoding a block on a circle}

For each $j$ fix $0<\rho_j<1/8$ with $4\rho_j<\eps_j$ and let
\[
       E_j=\bigcup_{s\in G_j}
       \left[\frac{s+2\rho_j}{L_j},\frac{s+1-2\rho_j}{L_j}\right]
                          \pmod1 .
\]
Then $m(E_j)>(1-\eps_j)(1-4\rho_j)>1-2\eps_j$. In every cell
$s$, good or not, prescribe the real value $b_j(s)$ on the
slightly larger interval with margins $\rho_j/L_j$.
Interpolate continuously over the remaining gaps on the circle
and choose a real trigonometric polynomial $p_j$ approximating
the resulting function uniformly within $\tau_j$. For $t\in E_j$,
$d\in D_j$ and any $h$ with $\dist{h-d/L_j}<\rho_j/L_j$ we have
\begin{equation}\label{eq:stepcircle}
                  \dist{p_j(t+h)-p_j(t)-1/2}<2\tau_j .
\end{equation}
Indeed, if $t$ was in the smaller interval of cell $s$, then
$t+h$ lies in the larger one of cell $s+d$; now use
\eqref{eq:flip}. The same $E_j$ works for every $d\in D_j$.

We shall take $f_j(x)=p_j(q_jx)$ and use only its one-step
coboundary $\Delta_\alpha f_j=f_j(\,\cdot+\alpha)-f_j$ in
the defining series of the skew product. For a fixed polynomial
$p(t)=\sum_{|a|\le b}c_a\ee(at)$ and $f(z)=p(qz)$, let
$\|\cdot\|_{\rm strip}$ denote the supremum on
$|\operatorname{Im}z|\le1$. Then
\begin{equation}\label{eq:strip}
  \|\Delta_\alpha f\|_{\rm strip}
       \le 2\pi \left(\sum_{|a|\le b}|a c_a|\right)
                         e^{2\pi bq}\dist{q\alpha}.
\end{equation}
This follows term by term from
$|\ee(aq\alpha)-1|\le 2\pi |a|\dist{q\alpha}$. For fixed
$p$ the right side tends to zero along \eqref{eq:fast}:
the quadratic decay in the exponent dominates the linear growth.
It is important that $p_j$ has already been chosen.

\subsection{The two time choices at each stage}

Put $M_0=1$ and $F_0=0$. At step $j$ we have
$F_{j-1}=\sum_{i<j} f_i$ and a bound $M_{j-1}$ on all
previously chosen times. Write $d_j^*=\max D_j$.
First take $q_j>j$ so large along \eqref{eq:fast} that
$f_j=p_j(q_j\,\cdot)$ satisfies
\begin{equation}\label{eq:small}
 \|\Delta_\alpha f_j\|_{\rm strip}<\frac{\tau 2^{-j}}{M_{j-1}},
 \quad
 \sup_{\dist{h}\le 2d_j^*/(q_j L_j)}
        \|F_{j-1}(\,\cdot+h)-F_{j-1}\|_\infty<\tau_j .
\end{equation}
Use \eqref{eq:strip} for the first inequality and uniform
continuity of the fixed earlier sum for the second.

Choose $P_j>M_{j-1}$ from the prescribed period sequence so that
\begin{equation}\label{eq:kr}
   \dist{P_j\alpha-\frac1{q_jL_j}}
                 <\frac{\rho_j}{q_jL_j d_j^*},
   \qquad \dist{P_j\beta}<\frac{\tau_j}{d_j^*}.
\end{equation}
For $j=1$ require $P_1>72/\eta$; for $j>1$ require
\eqref{eq:scales} and \eqref{eq:bud} for the ratio
$r_{j-1}=P_j/P_{j-1}$. The period chain gives divisibility.
The conditions in \eqref{eq:kr} form a nonempty open box,
so \eqref{eq:dens} permits any required lower bound on $P_j$.

For every $n=P_jd$, $d\in D_j$, equation \eqref{eq:kr} gives
\begin{equation}\label{eq:kn}
 \dist{n\alpha}<\frac{2d_j^*}{q_jL_j},\quad
 \dist{q_j n\alpha-d/L_j}<\frac{\rho_j}{L_j},\quad
 \dist{n\beta}<\tau_j .
\end{equation}
Next put $F_j=F_{j-1}+f_j$. Again using density, choose
$m_j>P_jd_j^*$ with
\begin{equation}\label{eq:vertical}
  \dist{m_j\alpha}<2^{-j},\qquad
  \dist{m_j\beta-\gamma}<2^{-j},\qquad
  \|F_j(\,\cdot+m_j\alpha)-F_j\|_\infty<2^{-j}.
\end{equation}
Only a sufficiently small neighborhood of $(0,\gamma)$ is
required since $F_j$ is continuous. Set $M_j=m_j$.

\subsection{Controlling all later modifications}

Define
\[
    \varphi=\sum_{i\ge1}\Delta_\alpha f_i,\qquad
    \varphi_n(x)=\sum_{a=0}^{n-1}\varphi(x+a\alpha).
\]
The series defining $\varphi$ converges uniformly on the strip
by \eqref{eq:small}, giving a real-analytic function on $\T$.
No convergence of the series of $f_i$ themselves is needed.
For $1\le n\le M_j$ telescoping its first $j$ summands gives
\begin{equation}\label{eq:tailanalytic}
 \|\varphi_n-(F_j(\,\cdot+n\alpha)-F_j)\|_\infty
    \le n\sum_{i>j}\frac{\tau 2^{-i}}{M_{i-1}}
    \le \tau 2^{-j}.
\end{equation}
In the last inequality $M_{i-1}\ge M_j$. Thus the same estimate
protects the times in $P_jD_j$ and the time $m_j$.

\subsection{Strict ergodicity and the compact avoiding set}

Let $T(x,y)=(x+\alpha,y+\beta+\varphi(x))$. This is an
analytic diffeomorphism with inverse
$(x,y)\mapsto(x-\alpha,y-\beta-\varphi(x-\alpha))$.
It preserves $\lambda_2=m\times m$ by integration on the fibers.
Points in distinct fibers retain their distance on the base;
points in a common fiber retain their vertical distance.
Thus $T$ is distal. It is also a compact group extension of
a rotation in the measure sense.

By \eqref{eq:vertical} and \eqref{eq:tailanalytic},
\[
          T^{m_j}(x,y)=(x+m_j\alpha,y+m_j\beta+\varphi_{m_j}(x))
              \longrightarrow (x,y+\gamma)
\]
uniformly. Every nonempty closed forward invariant subset is
therefore preserved in the forward direction by this vertical
rotation. Since $\gamma$ is irrational, it contains each whole
fiber it meets. Its projection is a nonempty closed forward
invariant subset of the irrational base rotation and hence all of
$\T$. This proves minimality. Every $T$-invariant probability
$\nu$ is invariant under the limiting rotation, by integrating
continuous functions, and therefore under all vertical rotations.
Its projection is $m$, so averaging any continuous $g$ gives
\[
  \int g\,d\nu=\int_{\T^2}\int_\T g(x,y+t)\,dm(t)\,d\nu(x,y)
                      =\int g\,d\lambda_2 .
\]
This proves unique ergodicity.

Finally put
\[
       E'=\bigcap_{j\ge1}\{x:q_jx\in E_j\},\qquad
       K=E'\times[0,1/2-6\tau]\subseteq\T^2 .
\]
These are compact. Multiplication by $q_j$ preserves $m$, whence
$m(E')\ge1-2\sum_j\eps_j>1-\eta/4$ and
\[
          \lambda_2(K)>(1-\eta/4)(1/2-6\tau)>1/2-\eta .
\]
For any $x$ with $q_jx\in E_j$ and $n=P_jd$ with $d\in D_j$, use
\eqref{eq:kn}, \eqref{eq:small}, \eqref{eq:stepcircle} at
$t=q_jx$, $h=q_jn\alpha$, and \eqref{eq:tailanalytic} to obtain
\begin{align*}
 \dist{n\beta+\varphi_n(x)-1/2}
 &\le \dist{n\beta}
      + |F_{j-1}(x+n\alpha)-F_{j-1}(x)|\\
 &\quad+\dist{f_j(x+n\alpha)-f_j(x)-1/2}+\tau 2^{-j}\\
 &<\tau_j+\tau_j+2\tau_j+\tau_j=5\tau_j .
\end{align*}
For $x\in E'$ this holds for every $n\in S$.
The vertical displacement thus has distance greater than
$1/2-5\tau$ from zero. Two points of the chosen vertical
interval have distance at most $1/2-6\tau$. Hence
$K\cap T^{-n}K=\varnothing$ for every $n\in S$.

\section[The torus rotation factor]{The half-turn and the Kronecker factor}
\label{sec:half}

Put $H(x,y)=(x,y+1/2)$. In the maximum metric on $\T^2$,
for every $n\in P_jD_j$ we have
\[
  d(T^n(x,y),H(x,y))\le\max(2/q_j,5\tau_j)
                \quad\text{whenever }q_jx\in E_j ,
\]
using $d_j^*<L_j$. The exceptional set has measure $<2\eps_j$.
Uniform continuity gives $U_T^ng\to U_Hg$ in $L^2$ along
$S$ for continuous $g$, and density gives the strong
limit on $L^2$. In particular the system is rigid along $2S$.
The convergence of the maps to $H$ along $S$ is in measure,
not uniform: uniform convergence to this fixed-point-free
translation would preclude arbitrarily late returns to a small ball.

By Lemma~\ref{le:kr} all eigenfunctions are fixed by $H$.
To see that they span the entire fixed space, use the larger
middle intervals used to approximate $b_j$ on \emph{all} cells.
They cover proportion $1-2\rho_j$ of the circle, and on them
$2p_j$ has distance at most $2\tau_j$ from an integer. Thus
\[
        \int_\T \dist{2f_j(x)}\,dm(x)\le2\tau_j+\rho_j.
\]
The right sides are summable. Hence
$\theta(x)=\sum_j 2f_j(x)\pmod1$ converges almost everywhere
in $\T$, by summability of the distances to zero. Subtracting
partial sums gives
$\theta(x+\alpha)-\theta(x)=2\varphi(x)\pmod1$ almost everywhere.
Consequently the factor map
\[
                   (x,y)\longmapsto (x,2y-\theta(x))
\]
intertwines $T$ with rotation by $(\alpha,2\beta)$ and pushes
Haar probability to Haar probability. This is an invertible
change of coordinates on the quotient $(x,2y)$ by $H$.
The characters of the rotation therefore span all $H$-invariant
functions after pullback. This identifies the Kronecker factor.
In both distal examples it is a proper factor, since the
involution is nontrivial. Thus both have measurable distal rank
exactly two: each is a compact extension of a rotation but does
not itself have discrete spectrum.

Thus the continuous presentation on the torus has circle
fibers over $x$, but over the \emph{full measurable Kronecker
factor} the fibers consist of two points, interchanged by $H$.
They have equal conditional weights by Haar invariance.

\begin{remark}
There is uniform rigidity on the torus along a separate sequence.
Let $R_\gamma(x,y)=(x,y+\gamma)$. Since $T^{m_j}\to R_\gamma$
uniformly, $T^{a m_j}\to R_{a\gamma}$ uniformly for every
\emph{fixed} positive integer $a$. Choose $a_i$ with
$\dist{a_i\gamma}\to0$, then $j_i$ strictly increasing so that
$T^{a_i m_{j_i}}$ is within $1/i$ of $R_{a_i\gamma}$ uniformly.
This gives uniform rigidity, hence rigidity on $L^2$ by density
of continuous functions. For a different relation between
uniform rigidity and Bohr denseness, see \cite{Guo}.
\end{remark}

\section[Shifted linear tests]{Why admissibility starts with the identity}
\label{sec:shift}

Every polynomial $n-b$, $b\in\Z$, is intersective: it has a
root modulo every positive integer. Even allowing these shifted
linear tests \emph{one at a time} would be incompatible with the
first witness. Indeed, using a singleton in a cycle of order $a$
would force the parameters to meet the class of $b$ modulo $a$.

\begin{prop}\label{pr:shift}
If $D\subseteq\N$ meets every residue class modulo every positive
integer, it gives measurable recurrence in every measurable
two-point skew product over an odometer with the product of Haar
and uniform probability.
\end{prop}

\begin{proof}
Write $Q(x,e)=(Rx,e+c(x))$, with $c$ taking values in $\fib$,
and let $c_t$ be the increment over $t$ steps. From a
positive-measure set with no return along $D$, take a slice
$B\times\{e\}$ of positive measure. There are just two possible
increments, so
\begin{equation}\label{eq:forced}
             c_t(x)=1\quad\text{a.e. on }B\cap R^{-t}B
                                      \qquad(t\in D).
\end{equation}
Approximate $B$ to within $\lambda(B)/6$ in measure by a union
of residue classes modulo a finite period $L$. Then
$\lambda(B\sd R^{-u}B)<\lambda(B)/3$ for every $u\in L\Z$.
Choose $2b\in D\cap 2L\Z$. It follows that
$C=B\cap R^{-b}B\cap R^{-2b}B$ has positive measure.

Along an increasing cofinal chain of periods $\ell_i$ choose
$t_i\in D$ with $t_i\equiv b\pmod{\ell_i}$. Then
$g\circ R^{t_i}\to g\circ R^b$ in $L^2(\lambda)$ for every $g$,
by eventual equality on finite-coordinate functions and
approximation. Apply this to $\ind_B$ and $\ind_B\circ R^b$.
On $C$, outside a set of measure tending to zero, both $R^{t_i}x$
and $R^{t_i+b}x$ belong to $B$. By \eqref{eq:forced} both
$c_{t_i}(x)$ and $c_{t_i}(R^bx)$ are one there.

Compute the increment over $b+t_i$ in the two possible orders:
\[
       c_b(R^{t_i}x)-c_b(x)=c_{t_i}(R^bx)-c_{t_i}(x)
                         \quad\text{in }\fib .
\]
The right side converges in measure to zero on $C$. On the
left the convergence above applies to the \emph{fixed} function
$c_b$, viewed as taking values in $\{0,1\}$. Thus $c_b(R^bx)=c_b(x)$
almost everywhere on $C$. This gives $c_{2b}=0$ there, contrary
to \eqref{eq:forced} at $2b\in D$.
\end{proof}

The distinction between individual and simultaneous tests matters:
the simultaneous test for $n$ and $n-1$ would fail on a two-cycle
for every parameter, without any odometer argument.

\section[One-level shifts]{Two versions of a tower construction}\label{sec:tower}

Keep exactly the $P_j,D_j$ chosen above. Write $h_j=P_j-1$.
Both weakly mixing witnesses will be two-point extensions of
rank-one transformations. For background on rank one and weak
limits of powers see \cite{Ryz}; for polynomial weak limits in
Chacon's example see \cite{JPRR}. Random displacements in
rank-one constructions go back to Ornstein \cite{Orn}.
Here we have a constraint: the periods $P_j$ have already
been chosen for the torus system, and every time in
\eqref{eq:S} must still reverse the fiber on one large event.
We reuse the odometer labels of Section~\ref{sec:odo} and allow
only a one-level error in the placement of each column.

Inside the next tower we will put copies of a tower of height
$h_j$ at levels
\[
                     iP_j-e_{j,i},\quad 0\le i<r_j,
                      \qquad e_{j,i}\in\{0,1\}.
\]
Thus moving by $dP_j$ misses the corresponding level of the
copy $d$ places ahead by at most one. Avoidance will be protected
against all three possible displacements at once.

\subsection{Choosing the placement errors}

Set $\nu_0=3/4$, $\nu_1=1/4$. Recall
$\zeta_j=2^{-j-6}$ in \eqref{eq:bud}.

\begin{lemma}\label{le:word}
For each $\zeta>0$ there is a threshold $r_*(\zeta)$ such
that for every $r\ge r_*(\zeta)$ there is a
binary word $e_0,\ldots,e_{r-1}$ with $e_0=e_{r-1}=0$ such that
for $a,b\in\{0,1\}$ and $1\le d\le\lfloor r/2\rfloor+1$,
\begin{equation}\label{eq:pairs}
 \left|\frac{\#\{0\le i<r-d:(e_i,e_{i+d})=(a,b)\}}{r-d}
                         -\nu_a\nu_b\right|<\zeta .
\end{equation}
\end{lemma}

\begin{proof}
Take independent letters with probabilities $\nu_0,\nu_1$.
For fixed $a,b,d$ the expected count is $(r-d)\nu_a\nu_b$.
Changing one letter affects at most two summands. Hence the
bounded differences estimate gives for the count $Z$
\[
       \Pr(|Z-\EE Z|\ge t)\le 2\exp(-t^2/(8r)).
\]
Indeed the conditional expectations on revealing successively
the letters have centered martingale increments bounded by $2$.
Convexity bounds each conditional exponential moment by
$\cosh(2\lambda)\le e^{2\lambda^2}$; iterate and optimize
exponential Markov at $\lambda=t/(4r)$ for both signs.
Taking $t=\zeta(r-d)/2$, using $r-d\ge r/3$ for $r\ge 12$,
and summing over at most $4r$ tests gives failure probability
tending to zero. Resetting the two endpoints alters a count
by at most four, absorbed by the remaining tolerance.
\end{proof}

When choosing $P_{j+1}$ we required $r_j=P_{j+1}/P_j$ to be
sufficiently large for
Lemma~\ref{le:word} with $\zeta=\zeta_j$. There are two placement rules, used on
separate probability spaces. Both have $e_{j,0}=e_{j,r_j-1}=0$.
\begin{enumerate}[labelwidth=1.9em,leftmargin=2.4em]
\item[\textup{(R)}] Write $r_j=M_j' L_j+a$, $0\le a<L_j$. On
each complete copy $h$ of the word of length $L_j$,
$0\le h<M_j'$, make the bit $e_{j,i}$ constant. The successive
bits on these copies repeat $0,0,1,0,0,1,\ldots$, except that
the final complete copy is set to zero. Use zero on the
incomplete remainder as well.
\item[\textup{(M)}] At every stage take a word satisfying
\eqref{eq:pairs} with $\zeta=\zeta_j$.
\end{enumerate}
In (R) the chosen differences never see the boundary between
two complete words on the good columns. A separate shift by
one whole word will see that boundary, and will rule out
nontrivial eigenvalues. In (M) both pairs $(0,0)$ and $(0,1)$
occur at least $\kappa r_j$ times for each allowed $d$, where
we may take $\kappa=1/24$: indeed $(3/16-1/32)/3>1/24$.
Biasing the bits away from fairness will make the limit operator
bounded below.

\subsection{The base and the fiber labels}

For either rule begin with $P_1-1$ intervals of length
$1/P_1$, stacked as a tower, and a reserve interval of length
$1/P_1$. Cut every stage-$j$ level into $r_j$ equal parts.
Insert
\[
                   1+e_{j,i}-e_{j,i+1}\in\{0,1,2\}
\]
spacers above column $i$ for $0\le i<r_j-1$, none above the
last, and stack in order. Since the endpoint bits vanish,
there are $r_j-1$ spacers, the next height is
$r_j(P_j-1)+r_j-1=P_{j+1}-1$, and column $i$ starts at
\begin{equation}\label{eq:start}
                    a_{j,i}=iP_j-e_{j,i}.
\end{equation}
The new levels have length $1/P_{j+1}$; cutting the reserve
into $r_j$ equal intervals supplies precisely the spacers and
a new reserve of length $1/P_{j+1}$.

Each partial transformation moves up one level by the
order-preserving translation. These partial maps and their
inverses extend the previous ones; the undefined domain and
range each have measure $2/P_j$ at stage $j$. Their limits
define an invertible transformation $R$ on an invariant
conull space $(X,\lambda)$ with Lebesgue probability. The
partitions $\mathcal P_j$ into the tower levels and the reserve
refine one another and generate modulo null sets, since their
interval lengths tend to zero. The base is ergodic: a bounded
invariant function has equal averages on all levels of a tower.
The tower fills measure $1-1/P_j$, so the conditional
expectations converge in $L^2$ to the constant mean, and also
to the function itself.

Use the identical label $c_j(i)$ and good columns $I_j$ as
in Section~\ref{sec:odo}. Recall \eqref{eq:repeat}: on the set $I_j$ of
relative size $>1-2\eps_j$, every $d\in D_j$ stays within one
complete word of length $L_j$ and changes $c_j$ by one. The
destination need not itself be good. Also $\max D_j<L_j$ and
hence $\max D_j/r_j<\eps_j\to0$.

Define $H_j:X\to\fib$ to equal $c_j(i)$ throughout copy $i$
of the stage-$j$ tower inside the stage-$(j+1)$ tower. Set it
equal to zero on new spacers and on the reserve. It is a
fixed function: later cuts do not change old values. There
are two consequences.
\begin{itemize}
\item For $k<j$ every copy of the stage-$j$ tower repeats the
same $H_k$ profile, since $H_k$ is $\mathcal P_{k+1}$-measurable.
\item On an orbit segment moving from level to level within the
stage-$(j+1)$ tower,
all $H_k$ for $k>j$ are constant, since that segment remains
in a single copy of the stage-$k$ tower at each later cut.
\end{itemize}
A one-step change in $H_j$ occurs only on entry to or exit
from one of the $r_j$ copies. The top levels of the copies
and the preimages of their bottom levels together have measure
at most $2r_j/P_{j+1}=2/P_j$. In particular the sum
\begin{equation}\label{eq:phi}
 \psi(x)=\sum_{j\ge1}\big(H_j(Rx)-H_j(x)\big)
                  \ \text{in }\fib
\end{equation}
has only finitely many nonzero terms almost everywhere, by
Borel--Cantelli. Pass to the invariant conull set where this
holds along the entire orbit.
On the product with the uniform two-point probability define
\[
     T(x,z)=(Rx,z+\psi(x)),\qquad K(x,z)=(x,z+1).
\]
These maps commute and preserve product measure $\mu$.
For $T^n(x,z)=(R^n x,z+\psi_n(x))$, all $n\in\Z$, telescoping
over the finitely many steps gives
\begin{equation}\label{eq:sumphi}
           \psi_n(x)=\sum_{k\ge1}(H_k(R^n x)-H_k(x)).
\end{equation}
In particular $\psi_0=0$ and $\psi_{-1}(x)=-\psi(R^{-1}x)$.
We never form the possibly divergent sum of the labels themselves.

\subsection{Exact avoidance with an error of one level}

Suppose that $x$ is in column $i$ at internal level
$2\le l\le P_j-4$. We call these the safe levels. For any
integer $d>0$ with $i+d<r_j$, put
$n=P_jd$, $\Delta=e_{j,i+d}-e_{j,i}$ and
$\theta=c_j(i+d)-c_j(i)$ in $\fib$. Then
\begin{equation}\label{eq:local}
 a_{j,i}+l+n=a_{j,i+d}+l+\Delta,\qquad
                         \Delta\in\{-1,0,1\}.
\end{equation}
Both internal levels are in the indicated copies and the whole
orbit segment stays in the next tower. The stage-$j$ label
changes by $\theta$, while all higher labels are unchanged.
For $k<j$, the value of $H_k$ at the destination is its value
at $R^\Delta x$ by repetition of the lower profiles. At the
source the displacement $\Delta$ changes no label of index
$\ge j$. Thus \eqref{eq:sumphi} gives
\begin{equation}\label{eq:localphi}
                 \psi_n(x)=\theta+\psi_\Delta(x)\pmod 2 .
\end{equation}

For $i\in I_j$ and $d\in D_j$ we have $\theta=1$.
Let $W_j$ be the base points satisfying $i\in I_j$ and the safe
level condition. Then
\[
 \lambda(W_j)=\frac{|I_j|(P_j-5)}{r_jP_j}
                              \ge1-2\eps_j-5/P_j .
\]
Set
\[
 E=\bigcap_{j\ge1}W_j\ \cap\
        \{x:\psi(x)=\psi(R^{-1}x)=0\},\qquad A=E\times\{0\}.
\]
Because $\lambda\{\psi\ne0\}\le2\sum_j P_j^{-1}$, we have
\[
   \lambda(E)\ge1-2\sum_j\eps_j-9\sum_jP_j^{-1}>1-2\eta
\]
by \eqref{eq:bud}. On $E$ the three possible $\psi_\Delta$
are all zero. By \eqref{eq:localphi}, each $n\in S$ takes the
entire event $A$ into the opposite fiber. This proves
\eqref{eq:zero} for both rules, before any spectral argument.

\section[Limits of powers]{Limits of powers and the rigid witness}\label{sec:weak}

Let $U=U_T$, $V=U_K$ on the whole $L^2$ of either extension.
Write
\[
 Q(z)=\tfrac58+\tfrac3{16}(z+z^{-1}),\qquad
 Q(e^{it})=\tfrac58+\tfrac38\cos t\in[1/4,1].
\]
In particular $Q(U)$ is invertible and $Q(e^{it})=1$ only
at $e^{it}=1$.

\subsection{Counting displacements}

For $1\le d<r_j$ let $\mathcal I\subseteq\{0,\ldots,r_j-d-1\}$
be any set of columns on which $c_j(i+d)-c_j(i)=\theta$ is constant.
For $s\in\{-1,0,1\}$ put
\[
 w_s=\frac1{r_j}\#\{i\in\mathcal I:e_{j,i+d}-e_{j,i}=s\}.
\]
We record the following comparison, valid for both placement
rules. For fixed $f,g\in L^2$, if $|\mathcal I|/r_j\to1$ then
\begin{equation}\label{eq:weight}
 \langle U^{P_jd}f,g\rangle
   =\sum_{s=-1}^1 w_s\langle V^\theta U^s f,g\rangle+o(1).
\end{equation}
The estimate is uniform over choices of $d,\theta,\mathcal I$
for which the omitted proportion tends uniformly to zero.

To see this, take bounded $f,g$ depending only on the fiber
coordinate and $\mathcal P_N$ for some fixed $N$. Such functions
are dense. For $j>N$ on the safe levels of column $i\in\mathcal I$,
\eqref{eq:local} and \eqref{eq:localphi} give
\[
         f(T^{P_jd}(x,z))=f(K^\theta T^\Delta(x,z)).
\]
The two base points lie at the same internal level in copies of
the same stage-$j$ tower, and the fiber coordinates agree.
The omitted portion has measure at most
$1-|\mathcal I|/r_j+5/P_j$.

For fixed $s$, the value of
$f(K^\theta T^s(x,z))\overline{g(x,z)}$ on a safe level is
independent of the column once the level and fiber coordinate
are specified. Indeed only labels of index below $j$ can change
during this one step. Thus its integral over the safe levels
of one column is $1/r_j$ times its integral over the safe levels
of \emph{all} columns. The latter differs from
$\langle V^\theta U^s f,g\rangle$ by at most
$5\|f\|_\infty\|g\|_\infty/P_j$. Sum according to $\Delta$ to
obtain \eqref{eq:weight}; density and the uniform operator norm
bounds give it for all test vectors. This computation requires
no independence between the labels and the placements.

\begin{prop}[Three limits]\label{pr:limit}
Uniformly for $d\in D_j$ as $j\to\infty$,
\begin{align}
 U^{P_jd}&\longrightarrow V
           &&\text{strongly in \textup{(R)}},\label{eq:flat}\\
 U^{P_jd}&\longrightarrow VQ(U)
           &&\text{weakly in \textup{(M)}}.\label{eq:irregular}
\end{align}
There is also a second limit in \textup{(R)}:
\begin{equation}\label{eq:wholecopy}
 U^{P_jL_j}\longrightarrow (U^{-1}+I+U)/3
                       \qquad\text{weakly}.
\end{equation}
Uniformity is for each fixed vector in the strong limit, and
each pair of fixed test vectors in the weak limit.
\end{prop}

\begin{proof}
For $d\in D_j$ take $\mathcal I=I_j$ and $\theta=1$. In (R)
the columns $i$ and $i+d$ are in the same complete copy of
the word of length $L_j$, so $\Delta=0$. Consequently
\eqref{eq:weight} gives weak convergence to $V$. Since $V$ is
unitary, testing against $Vf$ in the expansion of
$\|U^{P_jd}f-Vf\|_2^2$ gives \eqref{eq:flat}.

In (M) we can count instead on all $0\le i<r_j-d$, changing
each weight by at most $2\eps_j$. We have
$d/r_j<L_j/r_j<\eps_j\to0$, so \eqref{eq:pairs} applies and
gives, uniformly,
\[
   (w_{-1},w_0,w_1)\longrightarrow
            (\nu_0\nu_1,\nu_0^2+\nu_1^2,\nu_0\nu_1)
                     =(3/16,5/8,3/16).
\]
This proves \eqref{eq:irregular}.

For \eqref{eq:wholecopy} return to (R), now with $d=L_j$.
Use every column in the first $M_j'-1$ complete words. The
omitted proportion is at most $2L_j/r_j\to0$. At the same
position in the next word the label is unchanged, so $\theta=0$.
The differences of successive placement bits cycle through
$0,1,-1$, except possibly for the last transition. Since
$M_j'=\lfloor r_j/L_j\rfloor\to\infty$ and each transition
is counted $L_j$ times, each weight tends to $1/3$.
Equation~\eqref{eq:weight} gives the claimed limit.
\end{proof}

\subsection{Weak mixing for both systems, rigidity for one}

The blocks are finite and successive, since
$P_j\max D_j<P_{j+1}$. Thus \eqref{eq:flat} and
\eqref{eq:irregular} give limits along \emph{all} of $S$ in
their respective systems. An invariant vector in either case is
$V$-invariant (use $Q(1)=1$). Such vectors depend only on
the base and are constant by base ergodicity.

For (R), suppose $Uf=\lambda f$ with $f\ne0$. Testing
\eqref{eq:wholecopy} against $f$ gives
\[
         \lambda^{P_jL_j}\longrightarrow
                           (\lambda^{-1}+1+\lambda)/3.
\]
The left side has modulus one, so equality in the triangle
inequality forces $\lambda=1$. On the other hand, \eqref{eq:flat}
and $V^2=I$ give
\[
     \|U^{2n}f-f\|_2\le 2\|U^nf-Vf\|_2\longrightarrow0
                       \qquad(n\to\infty,\ n\in S)
\]
for every $f$. This gives the weakly mixing rigid witness.

For (M), an eigenvector of eigenvalue $\lambda$ has a nonzero
even or odd component under $V$ which is still an eigenvector,
as $V$ commutes with $U$. On that component \eqref{eq:irregular}
gives $\lambda^n\to\pm Q(\lambda)$ along $S$. Once again the
modulus forces $\lambda=1$. This proves weak mixing in (M).

\subsection{Hilbert-space generation and spectral disjointness}
\label{sec:pgen}

For (M), equation~\eqref{eq:irregular} proves
\eqref{eq:announced}.
For a free ultrafilter $p$ on $\Z$, define its weak operator
limit by
\[
             \langle U^p f,g\rangle
                    =p\text{-}\lim_{n}\langle U^nf,g\rangle .
\]
The scalar limits exist by compactness of closed bounded disks
and define a bounded sesquilinear form. In the terminology of
\cite[\S3.2, equation (7)]{FMZ}, generation by $\{p\}$ as a
Hilbert space means
\[
                       \overline{\operatorname{Ran} U^p}=L^2 .
\]
Every free $p$ containing $S$ contains every tail of $S$.
Thus $U^p=VQ(U)$, which is invertible with inverse of norm
at most four. This proves actual surjectivity, on $L^2$ and
also on the reducing subspace $L^2_0$ of functions of mean
zero. Here the ultrafilters are not assumed idempotent. Indeed, no
idempotent can give this operator: the weak limit associated
to an idempotent would satisfy $(U^p)^2=U^p$ by taking two
successive $p$-limits of $U^{m+n}$. If invertible it would
therefore equal $I$, whereas $\langle U^p\ind_A,\ind_A\rangle=0$
by \eqref{eq:zero}.

For clarity we spell out the spectral consequence; see also
\cite[Corollary~5(ii)]{FMZ}. Write $W$ for the Koopman operator of
a strongly mixing system on its mean-zero space. If $C$ is
a bounded intertwiner from the mean-zero space of our system
to that space, then $CU^n=W^nC$. Passing to the weak limit
along $S$ gives $CVQ(U)=0$, since $W^n\to0$ weakly.
Consequently $C=0$. This implies mutual singularity of the
reduced maximal spectral types by the spectral theorem: a
nonzero common part would give cyclic spectral representations
with overlapping measures. On a positive-measure common
piece one can restrict the density ratio to lie between two
strictly positive finite bounds. Identifying the functions on
that piece and extending by zero gives a nonzero bounded
intertwiner. The argument also works against every representation
with weak $p$-limit zero for the specified $p$.

The operator limit and exact avoidance describe different
features of this example. The former implies
$\langle VQ(U)\ind_A,\ind_A\rangle=0$ once we know
\eqref{eq:zero}, but this equality alone would only give
vanishing correlations in the limit. The pointwise identity
\eqref{eq:localphi} is what rules out every return to $A$,
including those at times in the first few blocks.

\section[Mild mixing]{Excluding rigidity along arbitrary sequences}
\label{sec:mild}

The limit along $S$ is not enough to deduce mild mixing. We
must exclude a nonconstant rigid function along a sequence
which might bear no relation to the prescribed times. Only
rule (M) is considered up to the conclusion of the proof of
Theorem~\ref{th:main}.

Here is the reason for imposing \eqref{eq:pairs} at every lag
up to half the number of copies. For a large time $n$ we can
choose a tower for which the displacement by $n$ is a nonzero
number of copies, plus a remainder of at most half a copy.
On many source levels two positive proportions of columns then
have destinations one level apart. If a function almost returns
to itself at time $n$, it must therefore change very little
between consecutive levels on a long interval. Ergodicity will
turn that local observation into invariance.

\subsection{Comparing two destinations}
\begin{lemma}\label{le:mild}
The base $R$ for rule (M) is mildly mixing.
\end{lemma}
\begin{proof}
Suppose $n_\ell\to\infty$ and $\|f\circ R^{n_\ell}-f\|_2\to0$.
Write $f_j=\EE(f\mid\mathcal P_j)$. Its value on level
$l=0,\ldots,P_j-2$ of the $j$th tower is denoted by $a_l$
when the stage is clear. These values repeat in each of that
tower's copies.

For any large $n=n_\ell$, choose $j$ so that
\[
                 P_j/2<n\le P_{j+1}/2.
\]
Write $q=P_j$, $r=r_j$, and choose a nearest integer $d$
to $n/q$. Then
\[
       1\le d\le \lfloor r/2\rfloor+1,\qquad
          t=n-dq,\quad |t|\le q/2 .
\]
Thus the interval
\[
          J=\{l\in\Z: 2\le l\le q-4,\quad 2\le l+t\le q-4\}
\]
has size at least $q/2-5$. For $l\in J$ set $k=l+t$. Formula
\eqref{eq:start} gives for all $0\le i<r-d$
\[
      a_{j,i}+l+n=a_{j,i+d}+k+e_{j,i+d}-e_{j,i}.
\]
These are actual tower levels. In particular the pairs
$(0,0)$ send $l$ to $k$ and the pairs $(0,1)$ send the
\emph{same} $l$ to $k+1$. Each class contains at least $\kappa r$
columns by \eqref{eq:pairs}. The estimate holds for
the particular $d$ determined by $n$, with the same constant
for every admissible $d$. The choice of $j$ is what
ensures that this comparison works even just below a nominal
tower height.

As $\ell\to\infty$ the chosen $j$ tends to infinity and
\[
          E_\ell=\|f_j\circ R^n-f_j\|_2^2\longrightarrow0
\]
by $\|f_j-f\|_2\to0$ and the assumed rigidity. Each level
in each copy has measure $1/(rq)$. Integrating over the first
pair class and then over the second gives
\[
 \frac1q\sum_{l\in J}|a_{l+t}-a_l|^2\le E_\ell/\kappa,\qquad
 \frac1q\sum_{l\in J}|a_{l+t+1}-a_l|^2\le E_\ell/\kappa.
\]
It follows that
\begin{equation}\label{eq:energy}
             \frac1q\sum_{k\in J+t}|a_{k+1}-a_k|^2
                            \le 4E_\ell/\kappa\to0 .
\end{equation}

Let $C_\ell$ be the union of the levels indexed by $J+t$ in
the stage-$j$ tower. These are \emph{whole levels}, not just
the pieces used for comparison. Consequently
\[
 \lambda(C_\ell)\ge\tfrac12-5/q,\qquad
 \lambda(C_\ell\triangle R^{-1}C_\ell)\le2/q.
\]
The second bound holds since the index set is one interval
of interior levels. Take a weak-star convergent subsequence
of the indicators in $L^\infty$ (the space $L^1$ is separable).
Its limit is invariant by the second bound, first testing
against bounded functions and then using density. Ergodicity
makes the limit a constant $c\ge1/2$.

The left side of \eqref{eq:energy} equals
$\int_{C_\ell}|f_j\circ R-f_j|^2\,d\lambda$.
The integrands converge in $L^1$ to $|f\circ R-f|^2$ by
Cauchy--Schwarz and $L^2$ convergence. Thus replacing $f_j$ by $f$
inside the integral costs $o(1)$ even on the varying $C_\ell$.
Weak-star convergence then applies to the fixed $L^1$ test
$|f\circ R-f|^2$, giving $0=c\,\|f\circ R-f\|_2^2$.
Since $c\ge1/2$, the function $f$ is invariant and thus constant.
\end{proof}

\subsection{Passing to the two-point extension}

Let $U^{n_\ell}f\to f$ in $L^2$ along any $n_\ell\to\infty$.
The two projections $(I\pm V)/2$ commute with $U$, so both
the even and the odd components are rigid along this sequence.
The even component is a base function, hence constant by
Lemma~\ref{le:mild}. Suppose the odd component $g$ is nonzero.
Then $|g|$ is even and rigid by the reverse triangle inequality,
so it is a constant. Normalize to $|g|=1$. Now $h=(Ug)\overline g$
is even, and
$\|U^{n_\ell}h-h\|_2\le 2\|U^{n_\ell}g-g\|_2\to0$
by the product rule for differences and the normalization.
Another use of the base lemma gives $h=\lambda_0$ constant.
But then $Ug=\lambda_0 g$, contradicting weak mixing since
$g$ is odd and nonzero. This proves mild mixing of the full
extension.

Neither placement rule changed the times in \eqref{eq:S}.
Together with Proposition~\ref{cor:vector} and the two distal
constructions, this completes the proof of Theorem~\ref{th:main}.
\hfill$\square$

\begin{cor}[What the mixing constructions require]\label{cor:all}
Suppose $D_j\subset\N$ are nonempty finite sets with labels
$b_j$ and good inputs $G_j$ satisfying \eqref{eq:flip} at each
length $L_j$, with $|G_j|>(1-\eps_j)L_j$ and
$\sum_j\eps_j<\eta/8$. For positive integer periods $P_j\mid P_{j+1}$ satisfying
\eqref{eq:scales}--\eqref{eq:bud}, the union
$\bigcup_jP_jD_j$ admits both weakly mixing witnesses of
Theorem~\ref{th:main}, with the stated measure bounds and
limits of powers.
\end{cor}
\begin{proof}
Repetition of the finite words in Section~\ref{sec:odo} gives
\eqref{eq:repeat}, including the same-copy property. From there
Sections~\ref{sec:tower}--\ref{sec:mild} use no coloring or
approximation hypothesis on $D_j$ or $P_j$.
\end{proof}

\end{document}